\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=237mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}

\newcommand{\R}{\mathbb R}

\newcommand{\ee}{\mathrm e}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert#1\rvert}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the fifty-ninth paper in the series \emph{Complex Geometry of Integers}.}
\newcommand{\rhoalt}{\widetilde\rho}
\newcommand{\rhob}{\rho^{\mathrm B}}

\newcommand{\dif}{\nabla}
\newcommand{\one}{\mathbf1}
\newcommand{\Rea}{\operatorname{Re}}
\hypersetup{pdftitle={CGI 59 — A Negative Coefficient at Order 512 and a Sharp Signed Discrete Birman Inequality at Every Order}}
\title[CGI 59 --- Signed discrete Birman inequalities]{CGI 59 --- A Negative Coefficient at Order 512\\
and a Sharp Signed Discrete Birman Inequality\\
at Every Order}
\begin{document}
\begin{abstract}
The alternative discrete Birman sequence of \v{S}tampach and
Waclawek has a negative coefficient at order \(512\), exponent \(64/63\)
and index \(513\). This rules out both universal nonnegativity and
pointwise improvement over the classical Birman weight in their
Conjecture~5.6. We prove the associated signed energy inequality
for every integer \(L\ge1\) and every real \(p>1\). Increasing
any single coefficient invalidates the inequality, even on finitely
supported sequences. Equality at finite energy forces the zero
sequence, and the constant is sharp on every tail. The proof pairs
increments of Jensen remainders with positive weighted tail sums.
These tails strictly dominate the corresponding classical Birman tails.
\end{abstract}
\maketitle

\section{A negative coefficient that cannot be removed}

For real \(x,y\), completing the square gives
\[
 (y-x)^2-\left(-x^2+\tfrac12 y^2\right)=\tfrac12(y-2x)^2\ge0 .
\]
At \(x=1,\ y=2\), the inequality \((y-x)^2\ge -x^2+y^2/2\) reads
\(1\ge1\). Replacing the coefficient of \(x^2\) by zero would
require \(1\ge2\). This elementary example illustrates the role of
a negative coefficient in the discrete inequality below.

At order \(L=512\) and exponent \(p=64/63\), the first three
coefficients of the alternative Birman sequence in \eqref{rho}
have the following values, rounded to ten significant digits.
\begin{center}
\begin{tabular}{@{}cr@{}}
\toprule
Index \(n\) & Coefficient \(\rhoalt_n\)\\
\midrule
\(512\) & \(+3.179228007\times10^{-2}\)\\
\(513\) & \(-2.171354196\times10^{-8}\)\\
\(514\) & \(+2.324431495\times10^{-9}\)\\
\bottomrule
\end{tabular}
\end{center}
Section~\ref{cert} certifies the signs and digits by integer arithmetic.
Theorem~\ref{signed} shows that replacing the middle entry by zero
breaks the inequality. In this case every nonzero finite-energy
sequence satisfies the original inequality strictly. We establish
the necessity of the negative term by constructing sequences for
which the gap tends to zero.

\subsection*{The alternative sequence}

Fix an integer \(L\ge1\) and a real \(p>1\). Write
\[
 \beta=p-1,\qquad b=1-\frac1p,\qquad
 (a)_j=\prod_{i=0}^{j-1}(a+i),\qquad
 \rhob_n=\frac{(b)_L^p}{n^{Lp}} .
\]
The product \((a)_0\) is one. All sequences \(u\) may be complex
and vanish at indices \(n<L\). Use the differences
\(\dif u_n=u_n-u_{n-1}\) and \(Du_n=u_{n+1}-u_n\).
For \(k\ge0\) put
\begin{equation}\label{ground}
 h_k=\binom{L+k-1}{L-1},\qquad
 g_{L+k}=h_k(L+k)^b,\qquad t_k=\dif^L g_{L+k},
\end{equation}
with \(g_n=0\) for \(n<L\). We shall prove \(t_k>0\).
The sequence under study is
\begin{equation}\label{rho}
 w_k=t_k^\beta,\qquad r_k=(-D)^L w_k,\qquad
 \rhoalt_{L+k}=\frac{r_k}{g_{L+k}^\beta}.
\end{equation}
These are the alternative coefficients in
\cite[Eqs.~(2.16)--(2.17)]{SW}. Dividing the original generating
sequence by \((L-1)!\) gives \eqref{ground} and leaves the quotient
unchanged. The power in the original difference operator is
\(x|x|^{p-2}\), with value zero at zero. Positivity of \(t_k\)
permits the ordinary power in \eqref{rho}.

\begin{thm}[A negative entry]\label{negative}
For \(L=512\) and \(p=64/63\),
\begin{equation}\label{bad}
 -21714<10^{12}\rhoalt_{513}<-21713 .
\end{equation}
\end{thm}

Definition~2.1 of \cite{SW} requires a weight to be nonnegative.
Thus Theorem~\ref{negative} disproves Conjecture~5.6(i) of \cite{SW}.
The classical coefficient \(\rhob_{513}\) is positive, so the same
example disproves the pointwise improvement in part~(ii).
It also rules out the expansion in part~(iii), since a convergent
sum of nonnegative terms at \(n=513\) cannot be negative.
An earlier counterexample to part~(iii) at \(L=2,\ p=11/10\)
uses secant slopes of normalized values \cite{TT}.
Our counterexample concerns the alternative sequence only.
The first sequence in \cite[Theorem~2.11]{SW} is different.

\begin{thm}[The signed inequality]\label{signed}
For every \(L\ge1\) and \(p>1\),
\begin{equation}\label{energy}
 \sum_{n\ge L}|\dif^L u_n|^p\ \ge\
 \sum_{n\ge L}\rhoalt_n |u_n|^p
\end{equation}
for every \(u\) with finite left side. The right side converges
absolutely. Moreover the following statements hold.
\begin{enumerate}
\item Increasing any one right-hand coefficient while keeping
all others fixed invalidates the inequality on finitely
supported sequences.
\item Equality at finite energy implies \(u=0\).
\item For every \(m\ge L\) and \(\eps>0\), some finitely
supported \(u\) vanishing below \(m\) has positive right side
and left side less than \(1+\eps\) times the right side.
\end{enumerate}
\end{thm}

Consequently \(\rhoalt\) is an optimal weight in the sense of
\cite[Definitions~2.1--2.2]{SW} exactly when it is termwise
nonnegative. In the example of Theorem~\ref{negative}, even
replacing the negative entries by zero breaks \eqref{energy}.
The weight for \(L=1\) goes back to Fischer, Keller and
Pogorzelski~\cite{FKP}. For this order \v{S}tampach and Waclawek
extend the inequality to complex sequences and establish optimality
\cite[Remark~5.5]{SW}. Their earlier work treats \(p=2\) at all
orders \cite{SW2}. Theorem~5.1 of \cite{SW} gives weight results for
integer \(p\ge2\), for \(3\le L\le7\) with \(p>2\), and for
\(L=1,2\) with \(p>1\).

For \(1\le L\le12\) and real \(p\ge2\), Corollary~6.1 of
\cite{CGI57} proves strict positivity and optimality of this same
sequence. Its proof uses alternating derivative signs up to order
twelve. The present argument uses positivity of weighted tails
and applies at every order, including exponents \(1<p<2\).
The parameters of Theorem~\ref{negative} lie outside both bounds
of the result in \cite{CGI57}.

The relevant sign condition concerns
\begin{equation}\label{T}
 T_k=\sum_{j\ge k}h_jr_j.
\end{equation}
We prove \(T_k>0\) for every \(k\). At the parameters of
Theorem~\ref{negative} one has \(T_1<T_2\).
The signed inequality uses positivity of these tails without
requiring them to decrease. Section~\ref{compare} proves the
stronger comparison
\begin{equation}\label{improve}
 \sum_{j\ge k}h_j g_{L+j}^\beta
 \bigl(\rhoalt_{L+j}-\rhob_{L+j}\bigr)>0\qquad(k\ge0).
\end{equation}

\section{An integer certificate for the negative entry}\label{cert}

\begin{proof}[Proof of Theorem~\ref{negative}]
Here \(b=1/64,\ \beta=1/63\). At \(n=L+1\) the inner differences
and the outer numerator are
\begin{align}
 W_j&=\sum_{i=0}^L(-1)^i\binom Li g_{L+1+j-i}
       \qquad(0\le j\le L),\label{W}\\
 S&=\sum_{j=0}^L(-1)^j\binom Lj W_j^{1/63},
 \qquad \rhoalt_{513}=S/g_{513}^{1/63} .\label{S}
\end{align}
The indices in \eqref{W} range from \(1\) through \(1025\).
The following finite calculation uses integer bounds on every
root, including the denominator.

Take \(B=2400,\ C=768\). For \(m\ge L\) set
\[
 a_m=\left\lfloor (m\,2^{64B})^{1/64}\right\rfloor,\qquad
 (l_m,u_m)=\binom{m-1}{L-1}(a_m,a_m+1).
\]
Six integer square roots give \(a_m\). Put \(l_m=u_m=0\)
for \(m<L\). These integers enclose \(2^B g_m\).
Starting with \(1\le m\le1025\), apply the simultaneous update
\[
 (l_m,u_m)\ \longleftarrow\ (l_{m+1}-u_m,\ u_{m+1}-l_m)
\]
to all adjacent pairs, shortening the list each time.
After \(L\) rounds, denote the resulting bounds for
\(2^B W_j\) by \(A_j,B_j\), numbering from \(j=0\).
Retain the original bounds for \(2^B g_{513}\) as well.

For each pair \(A,B'\) from this step, the following tests pass.
Take \(x=\lfloor(A2^{63C-B})^{1/63}\rfloor\) and check
\begin{equation}\label{root}
 A>0,\qquad
 x^{63}\le A2^{63C-B}\le B'2^{63C-B}<(x+2)^{63}.
\end{equation}
Only integer exponentiation is needed to verify the endpoints.
Use the bounds \(x,x+2\) in \eqref{S} in units of \(2^{-C}\).
For an even \(j\) use the lower endpoint in the lower sum,
and for an odd \(j\) use the upper endpoint. Reverse those
choices in the upper sum. Their difference is \(2^{L+1-C}\)
in the original units. The numerator is negative, so the lower
ratio uses the lower denominator and the upper ratio the upper
denominator. Outward rounding gives the following enclosures.
In each row the second column is a lower bound and adding one
gives an upper bound.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Integer lower bound\\
\midrule
\(10^{35}S\) & \(-2401082649494353612876095319\)\\
\(10^{35}\rhoalt_{513}\) & \(-2171354195932682844120493589\)\\
\bottomrule
\end{tabular}
\end{center}
These comparisons imply \eqref{bad}. The script
\texttt{signed\_example.py} includes one extra index on either
side to check neighboring values. The independent calculation
in \texttt{direct.py} uses \eqref{W} as a binomial sum and
checks all endpoints by integer powers on decimal grids.

For the opening table, put \(n=L+k\), \(k=0,1,2\). The calculation
above also bounds \(r_k\) after shifting the starting index in
\eqref{W} from \(L+1\) to \(L+k\). The denominator is positive
and \(64\cdot63=4032\), so
\[
 \abs{\rhoalt_n}^{4032}
 =\frac{\abs{r_k}^{4032}}{n\binom{n-1}{511}^{64}}.
\]
The script \texttt{opening.py} raises the endpoints of each proposed
rounding interval for the absolute value to this power. It checks
by cross multiplication that the enclosure lies strictly between
them. The sign is the sign of \(r_k\).
\end{proof}

\section{Increasing Jensen remainders}\label{jensen}

In this section let \(t_i>0\) and
\(g_{L+k}=\sum_{i=0}^k h_{k-i}t_i\).
Temporarily allow any positive \(w\) with
\begin{equation}\label{decay}
 D^j w_k=O((1+k)^{-b-j})\quad(0\le j\le L).
\end{equation}
Keep \(r_k=(-D)^Lw_k\) and \eqref{T}. Summing from infinity
\(L\) times gives
\begin{equation}\label{inverse}
 w_i=\sum_{k\ge i}h_{k-i}r_k .
\end{equation}
Each summation telescopes and \eqref{decay} removes the boundary
terms. Absolute convergence follows from
\(h_k|r_k|=O((1+k)^{-1-b})\).
For \(v_i=\dif^Lu_{L+i}\) set
\[
 z_i=v_i/t_i,\qquad m_k=u_{L+k}/g_{L+k},\qquad
 a_{ki}=
 \begin{cases} h_{k-i}t_i/h_k,&0\le i\le k,\\0,&i>k.\end{cases}
\]
Since \(u\) vanishes below \(L\), summing from the left gives
\(u_{L+k}=\sum_{i\le k} h_{k-i} v_i\).
This inversion also holds for \(g\) in \eqref{ground}.
Thus \(m_k\) is the mean of the \(z_i\) with masses \(a_{ki}\)
and total mass \(A_k=g_{L+k}/h_k\).

For \(\phi(z)=|z|^p\), define
\[
 E_k=\sum_{i\le k} a_{ki}\phi(z_i)-A_k\phi(m_k),\qquad
 \mathcal B(z,y)=\phi(z)-\phi(y)-p|y|^{p-2}\Rea(\bar y(z-y)).
\]
The last term is zero at \(y=0\). Strict convexity on
\(\C\simeq\R^2\) gives \(\mathcal B(z,y)\ge0\) with equality
exactly at \(z=y\).

\begin{lem}\label{abel}
The remainders satisfy \(E_0=0,\ E_k\ge E_{k-1}\).
For finite support one has
\begin{align}
 &\sum_{i\ge0}\frac{w_i}{t_i^\beta}|v_i|^p
 -\sum_{k\ge0}\frac{r_k}{g_{L+k}^\beta}|u_{L+k}|^p \notag\\
 &\hspace{13mm}=\sum_{k\ge0} h_kr_kE_k
 =\sum_{k\ge1}T_k(E_k-E_{k-1}).                 \label{identity}
\end{align}
If \(r_k\ge0\) eventually and \(w_i/t_i^\beta\) is bounded,
the same identities hold with absolute convergence whenever
\(\sum_i|v_i|^p<\infty\).
\end{lem}
\begin{proof}
The ratios \(h_{j+1}/h_j=1+(L-1)/(j+1)\) decrease weakly in
\(j\). Thus \(a_{ki}\ge a_{k-1,i}\) for every \(i\).
Expanding the preceding row about the current mean gives
\begin{align}
 E_k-E_{k-1}
 &=A_{k-1}\mathcal B(m_{k-1},m_k)\notag\\
 &\quad+\sum_{i=0}^k(a_{ki}-a_{k-1,i})\mathcal B(z_i,m_k)
 \ \ge0 .                                               \label{inc}
\end{align}
This uses the vanishing of the weighted linear term about each
row's own mean. The division by \(h_k\) makes the masses monotone.

Multiplying \(E_k\) by \(h_k r_k\), summing and using
\eqref{inverse} proves the first equality in \eqref{identity}.
Indeed the first sum becomes \(\sum_i w_i t_i|z_i|^p\).
The second equality follows on expanding \(E_k\) as the sum of
its increments. For finite support the first calculation involves
only finitely many nonzero \(v_i\), and \(E_k\) is bounded.

For the extension observe that
\[
 \sum_{k\ge i}h_{k-i}|r_k|
 =w_i+2\sum_{\substack{k\ge i\\r_k<0}}h_{k-i}|r_k|
 \le C t_i^\beta ,
\]
since the correction involves only finitely many \(i\).
This gives absolute convergence for the first term of \(E_k\)
after multiplication by \(h_k|r_k|\). Jensen's inequality
bounds the second term by the first. Finally
\(\sum_{j=1}^k(E_j-E_{j-1})=E_k\) with nonnegative increments
justifies the last exchange too.
\end{proof}

\section{A completely monotone quotient}\label{quot}

Return to \eqref{ground}. Put
\[
 f(x)=\frac{x^b}{(L-1)!}\prod_{j=1}^{L-1}(x-j),\qquad
 t(s)=D^Lf(s),\qquad c=\frac{(b)_L}{(L-1)!},
\]
where \(f(0)=0\) and \(D\) takes unit forward differences.
Then \(t(k)=t_k\) for \(k\ge0\).
Recall that a function is completely monotone if its derivatives
of all orders, including zero, have alternating weak signs
starting with a nonnegative value. A nonnegative function with
completely monotone derivative is a Bernstein function.

\begin{lem}\label{bern}
The function \(t\) is positive on \([0,\infty)\) and completely
monotone on \((0,\infty)\). The function \(s\,t(s)\) is Bernstein.
At infinity \(t(s)=cs^{b-1}(1+O(s^{-1}))\), with a convergent
power series in \(1/s\) after division by \(s^{b-1}\).
\end{lem}
\begin{proof}
Complete monotonicity was proved in \cite[Lemma~5.2]{SW}.
We give the representation needed for the remaining statements.
Let \(e_m\) denote the \(m\)th elementary symmetric function of
\(1,\ldots,L-1\), with \(e_0=1\). Expansion and differentiation give
\begin{equation}\label{diff}
 f^{(L)}(x)=c\sum_{m=0}^{L-1}
 \frac{e_m(1-b)_m}{\prod_{j=1}^m(L+b-j)}x^{b-1-m}.
\end{equation}
All coefficients are positive. For the sum \(U\) of \(L\)
independent uniform variables on \([0,1]\), repeated integration
gives \(t(s)=\E f^{(L)}(s+U)\) for \(s>0\).
At zero take the monotone limit on the right and use continuity of
the difference on the left. This gives positivity and the derivative
signs. Boundedness of \(U\) permits binomial expansion for \(s>L\),
giving the stated series.

To treat \(s\,t(s)\), let
\(\kappa_b=\sin(\pi b)/\pi\) and
\(Q_L(r)=\prod_{j=1}^{L-1}(1+r/j)\).
Use the beta integral
\[
 x^b=\kappa_b\int_0^\infty\frac{x r^{b-1}}{x+r}\dd r .
\]
Dividing \(x\prod_{j=1}^{L-1}(x-j)/(L-1)!\) by \(x+r\) gives
a quotient of degree \(L-1\) and remainder \((-1)^LrQ_L(r)\).
Take the finite difference inside the integral before separating
terms. The polynomial disappears. Writing \(1/(s+r)\) as a
Laplace integral and applying Tonelli's theorem yields
\begin{align}
 t(s)&=\kappa_b\int_0^\infty\ee^{-sx}M(x)\dd x,\notag\\
 M(x)&=(1-u)^L\int_0^\infty r^bQ_L(r)u^r\dd r,\qquad
 u=\ee^{-x}.                                           \label{density}
\end{align}
Differentiating at \(x>0\) and shifting the term with \(u^{r+1}\)
by one unit gives
\begin{equation}\label{dec}
 -M'(x)=(1-u)^{L-1}\int_0^\infty
 rQ_L(r)\bigl[r^b-(r-1)_+^b\bigr]u^r\dd r>0 .
\end{equation}
The shift uses \((r+L-1)Q_L(r-1)=rQ_L(r)\).
Integrating monomials in \eqref{density} shows
\(M(x)=O(x^{-b})\) at zero and \(M(x)\to0\) at infinity.
Substitute \(M(x)=\int_x^\infty(-M'(y))\dd y\)
and exchange the nonnegative integrals to get
\[
 s\,t(s)=\kappa_b\int_0^\infty(1-\ee^{-sx})(-M'(x))\dd x .
\]
The integral is finite. Differentiation on compact subintervals
of \(s>0\) proves the Bernstein property.
\end{proof}

\begin{lem}\label{power}
If \(F>0\) is completely monotone and \(sF(s)\) is Bernstein,
then \(F(s)^\alpha/s\) has strictly positive alternating derivatives
of every order for every real \(\alpha>-1\).
\end{lem}
\begin{proof}
Let \(m=\lceil\alpha\rceil\ge0,\ \theta=m-\alpha\in[0,1)\).
Write
\[
 F(s)^\alpha/s=F(s)^m s^{\theta-1}(sF(s))^{-\theta}.
\]
The first factor is completely monotone by the product rule.
For \(G=sF(s)\), each term of the \(j\)th derivative of
\(G^{-\theta}\) has a nonnegative numerical multiplier,
a derivative of order \(a\) of \(x^{-\theta}\), and \(a\)
positive-order derivatives of \(G\) of total order \(j\).
Its sign is \((-1)^a(-1)^{j-a}=(-1)^j\) or it vanishes.
The middle factor has all strict signs, and the other factors
are positive at order zero.
\end{proof}

\begin{prop}\label{tails}
For \(w\) in \eqref{rho}, condition \eqref{decay} holds and
\begin{align}
 t_k^p&\sim c^p/k,\qquad
 r_k=c^\beta(b)_L k^{-L-b}(1+O(k^{-1})),\label{asym}\\
 T_0&=w_0,\qquad
 T_k=k h_k(-D)^{L-1}V(k)>0\quad(k\ge1),
 \qquad V(s)=t(s)^\beta/s.                             \label{Tformula}
\end{align}
\end{prop}
\begin{proof}
Since \((b-1)\beta=-b\), Lemma~\ref{bern} gives
\(t(s)^\beta=c^\beta s^{-b}(1+O(s^{-1}))\)
with termwise differentiable expansion near infinity.
The integral representation of finite differences by derivatives
then gives \eqref{decay} and \eqref{asym}.
The first formula for \(T_0\) is \eqref{inverse}.
For \(k\ge1\), expand the differences of \(w_k=kV(k)\).
Using \((k+1)h_{k+1}=(k+L)h_k\) yields
\begin{align*}
 h_kr_k&=k h_k(-D)^{L-1}V(k)\\
       &\quad -(k+1)h_{k+1}(-D)^{L-1}V(k+1).
\end{align*}
The first term is \(O(k^{-b})\), so summation gives
\eqref{Tformula}. Lemma~\ref{power} and integration over
\([0,1]^{L-1}\) yield strict positivity, directly from \(V>0\)
when \(L=1\).
\end{proof}

As a check at the parameters of Theorem~\ref{negative},
\eqref{Tformula} and the same root enclosures give
\[
 0.96970689<T_1<0.96970690,\qquad
 0.96971918<T_2<0.96971919 .
\]
Indeed \(T_1-T_2=512r_1<0\). The identity \eqref{identity}
uses the signs of \(T_k\) themselves.

\begin{proof}[Proof of \eqref{energy} and non-attainment]
Now \(w_i/t_i^\beta=1\), and \(r_k\) is eventually positive
by \eqref{asym}. Lemma~\ref{abel} and Proposition~\ref{tails}
prove absolute convergence and the inequality. Equality forces
each increment in \eqref{inc} to vanish, hence all \(m_k\)
are the same. Then \(u\) is a constant multiple of \(g\).
By \eqref{asym}, \(\sum_k t_k^p=\infty\), so only the zero
multiple has finite energy.
\end{proof}

\section{Criticality and sharpness on tails}\label{cut}

We keep \(g,t\) from \eqref{ground}. The estimates below also apply
to the variants of \(w\) in Section~\ref{compare}.

\begin{lem}\label{cutoff}
Suppose \eqref{decay} holds and \(T_k>0\) for all \(k\ge1\).
There exist finitely supported \(u^{(N)}\) equal to \(g\) up to
index \(N\) for which the difference in \eqref{identity} is
\(O((\log N)^{1-q})\), where \(q=\min(p,2)>1\).
\end{lem}
\begin{proof}
Choose smooth \(0\le\eta\le1\), equal to one on
\((-\infty,0]\) and zero on \([1,\infty)\). For \(N>2L\) put
\[
 \eta_n=\eta\left(\frac{\log(n/N)}{\log N}\right),\qquad
 u^{(N)}_n=g_n\eta_n\quad(n\ge L),\qquad M=N^2+L .
\]
Set \(\eta_n=1\) for \(n<L\). Then \(m_k=\eta_{L+k}\). For \(n=L+i\),
\begin{equation}\label{zeta}
 |z_i-\eta_n|\le\frac{C}{\log N}\one_{\{N\le n\le M\}} .
\end{equation}
Indeed on the transition range the \(a\)th derivative of the
continuous cutoff is \(O(n^{-a}/\log N)\) locally for
\(1\le a\le L\), giving the same bound on \(\dif^a\eta_n\).
Use the product rule
\[
 \dif^L(g\eta)_n=\sum_{a=0}^L\binom La
                 (\dif^{L-a}g)_{n-a}\dif^a\eta_n .
\]
The first term is \(t_i\eta_n\). For \(a\ge1\) the difference
of \(g\) is \(O(n^{a+b-1})\) by differentiation of \(f\).
Divide by \(t_i\asymp n^{b-1}\). Elsewhere the cutoff is constant
on the entire difference stencil, proving \eqref{zeta}.

For bounded \(z,y\), \(\mathcal B(z,y)\le C|z-y|^q\).
For \(p\ge2\) use the bounded Hessian of \(\phi\) on bounded sets.
For \(1<p<2\), if \(|z-y|\ge |y|/2\), bound each term directly
by \(C|z-y|^p\). Otherwise the segment stays at distance at
least \(|y|/2\) from zero, giving the bound
\(C|y|^{p-2}|z-y|^2\le C|z-y|^p\).
Using \(E_k=\sum_i a_{ki}\mathcal B(z_i,m_k)\),
\(a_{ki}\le t_i\), and the Lipschitz bound on \(\eta\), for
\(N\le n=L+k\le M\) we obtain
\[
 E_k\le\frac{C}{(\log N)^q}\sum_{j=L}^n
     j^{b-1}(1+\log(n/j))^q
 \le \frac{C n^b}{(\log N)^q}.
\]
The last estimate follows by grouping
\(n/2^{a+1}<j\le n/2^a\) and summing
\(2^{-ab}(1+a)^q\).

For \(n<N\), \(E_k=0\). For \(n>M\), \(m_k=0\) and \(z_i=0\)
when \(L+i>M\). Otherwise
\(|z_i|\le C(1+\log(M/(L+i)))/\log N\), by \eqref{zeta}
and the cutoff at \(M\). The same grouping gives
\(E_k\le C M^b/(\log N)^p\). Since \(h_k|r_k|=O(n^{-1-b})\),
\begin{align*}
 0\le\sum_k h_k r_k E_k
 &\le\frac{C}{(\log N)^q}\sum_{n=N}^M\frac1n
     +\frac{CM^b}{(\log N)^p}\sum_{n>M}n^{-1-b}\\
 &=O((\log N)^{1-q}).
\end{align*}
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{signed}]
Increasing a fixed right coefficient by \(\delta>0\) would
subtract \(\delta g_n^p>0\) from the difference for every
sufficiently large \(N\), contradicting Lemma~\ref{cutoff}.
The same argument forbids decreasing any one left coefficient,
since the corresponding difference eventually equals \(t_i>0\).

By \eqref{asym}, \(r_k g_{L+k}\sim c^p/k\).
Thus the right side for the cutoff tends to positive infinity,
since it already diverges on \(L\le n\le N\) and the remaining
terms are eventually positive. Fix \(m\ge L\) and set the
entries below \(m\) to zero. This changes only finitely many
summands on either side, by fixed amounts for large \(N\).
Their ratio still tends to one. This proves sharpness on every
tail.
\end{proof}

\section{A strict comparison on weighted tails}\label{compare}

The following positive pair of sequences gives
\eqref{improve} despite the failure of pointwise comparison.
For \(d>0\) put
\[
 q_d(s)=c(s+d)^{b-1},\qquad
 w_k^d=q_d(k)^\beta,\quad r_k^d=(-D)^L w_k^d,\quad
 \rho^d_{L+k}=\frac{r_k^d}{g_{L+k}^\beta},\quad
 \sigma^d_k=\frac{w_k^d}{t_k^\beta}.
\]

\begin{thm}\label{pair}
For
\[
 L/2\le d\le d_*:=L/2+\frac{\beta L(L-1)}{2(L+b)}
\]
and every \(k\ge0\),
\begin{equation}\label{positivepair}
 0<\sigma^d_k<1,\qquad
 \rho^d_{L+k}>\rhob_{L+k},\qquad
 T_k>\sum_{j\ge k}h_jr_j^d>0 .
\end{equation}
The inequality
\[
 \sum_{i\ge0}\sigma^d_i|\dif^L u_{L+i}|^p
 \ge\sum_{k\ge0}\rho^d_{L+k}|u_{L+k}|^p
\]
holds for every finite-energy \(u\). On finite support no single
left coefficient can be decreased and no single right coefficient
can be increased. For \(d>d_*\) one has
\(\rho^d_n<\rhob_n\) for all sufficiently large \(n\).
\end{thm}

\begin{proof}
From \eqref{diff}, \(t(s)\ge c\E(s+U)^{b-1}>
c(s+L/2)^{b-1}\ge q_d(s)\) for \(s\ge0\), by strict Jensen.
For \(s>0\) the same argument with exponents \(b-1-j\)
after \(j\) derivatives shows that \(t-q_d\) has positive
alternating derivatives. This proves the assertion about \(\sigma^d\).

Write \(n=L+k\). By the integral representation of finite
differences and strict Jensen again,
\begin{align*}
 r_k^d&=c^\beta(b)_L\E(k+d+U)^{-L-b}
    > c^\beta(b)_L(n+d-L/2)^{-L-b},\\
 g_n^\beta\rhob_n&=c^\beta(b)_L n^{-L-b}
             \prod_{j=1}^{L-1}(1-j/n)^\beta.
\end{align*}
The log of the ratio of the lower bound in the first line to
the second line is at least
\[
 \frac{\beta L(L-1)/2-(L+b)(d-L/2)}{n}\ge0 .
\]
This uses \(\log(1+x)\le x\) for \(x>-1\).
The same displayed fraction is the first-order term of
\(\log(\rho^d_n/\rhob_n)\), with error \(O(n^{-2})\) by
boundedness of \(U\). Its sign reverses for \(d>d_*\).

For the tail comparison, \(s q_d(s)\) is Bernstein since
\[
 (s q_d(s))'=c\bigl[b(s+d)^{b-1}+(1-b)d(s+d)^{b-2}\bigr].
\]
Thus \(F_\theta=(1-\theta)q_d+\theta t\), \(0\le\theta\le1\),
satisfies Lemma~\ref{power}. With \(\alpha=\beta-1>-1\),
\[
 \frac{t(s)^\beta-q_d(s)^\beta}{s}
 =\beta(t(s)-q_d(s))\int_0^1\frac{F_\theta(s)^{\beta-1}}s\dd\theta
\]
has all alternating derivatives strictly positive. Differentiation
is uniform on compact subintervals of \(s>0\), by positivity and
smoothness. Apply the telescoping identity \eqref{Tformula}
to the difference for \(k\ge1\) and use \(w_0>w_0^d\)
for \(k=0\). Positivity of the smaller tail follows from \(r^d>0\).
Combining the last two comparisons proves \eqref{improve}.

Finally \(w^d\) satisfies \eqref{decay}, and \(\sigma^d\) is bounded.
Lemmas~\ref{abel} and \ref{cutoff} prove the asserted inequality
and both coefficient claims by the same fixed-index test.
\end{proof}

\subsection*{Verification}
The integer programs check \eqref{bad} in two ways.
They also check the signs of the two neighboring entries and
the strict inequality \(T_1<T_2\). Further rational tests examine
the two sums in \eqref{identity} and the telescoping coefficients.
The proofs of Theorems~\ref{signed} and \ref{pair} use no
computational assumption.

Run \texttt{python3 anc/run.py} from the extracted source directory.
The programs require only the Python standard library.
The full transcript is in \texttt{anc/verification.txt}.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research project and selected this result for the Complex Geometry of Integers series. He approved the opening example, the comparison of the three adjacent coefficients and the discussion of the result in CGI 57.

OpenAI's ChatGPT and Codex assisted with mathematical development, proof review, literature comparison, integer certificates, verification programs and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\emph{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}